\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{ink}{RGB}{18,68,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Roy van Rijn},pdftitle={Sharp multiplicity one for K3 point counts modulo p}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}

\newcommand{\F}{\mathbf F}
\newcommand{\qb}{\overline{\Q}}
\newcommand{\G}{G_{\Q}}
\newcommand{\Hdg}{\mathrm{Hdg}}
\newcommand{\dR}{\mathrm{dR}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\GL}{GL}
\title{Sharp multiplicity one for K3 point counts modulo \(p\)}
\author{Roy van Rijn}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For two projective K3 surfaces over \(\Q\), we compute the natural
density of primes \(p\) at which their point counts agree modulo \(p\).
Above \(39/40\) the transcendental Galois representations are isomorphic
at every prime \(\ell\), and the congruence holds at every common good
prime. Equality occurs precisely when the two surfaces have the same
degree-\(20\) Hodge endomorphism field and the ratio of two nonzero
periods of rational two-forms generates a quadratic extension of that
field. We give examples where the transcendental representations are
quadratic twists over \(\Q\) and examples where they are not.
The proof separates matrix coefficients on each component of
joint monodromy and identifies the remaining character by its action
on a holomorphic two-form.
\end{abstract}

\section{How often can two counts agree?}

Let \(X,Y\) be projective K3 surfaces over \(\Q\). Write \(n_Z(p)\)
for the number of points of the reduction of \(Z\) over \(\F_p\).
At a prime of good reduction the Frobenius trace on the subspace
spanned by geometric divisor classes carries a factor of \(p\).
Thus the congruence
\begin{equation}\label{eq:test}
                 n_X(p)\equiv n_Y(p)\pmod p
\end{equation}
tests the transcendental parts of second cohomology. Even there the
test can give no information at most primes. For example, on the K3
surface
\[
                    y^2=x^3-t(t^{11}+1)
\]
the transcendental trace vanishes away from the completely split primes
of \(\Q(\zeta_{66})\). A quadratic twist can agree with it even at half
of those split primes.

Fix \(\qb\subset\C\), and put \(G_K=\Gal(\qb/K)\) for a number field
\(K\subset\qb\). Write \(T_Z\) for the orthogonal complement of
\(\NS(Z_{\qb})_{\Q}\) in \(H^2(Z(\C),\Q(1))\), and \(V_{Z,\ell}\)
for its counterpart in \(\ell\)-adic cohomology. Let
\(E_Z=\End_{\Hdg}(T_Z)\), embedded in \(\C\) by the action on
\(H^{2,0}\) before the Tate twist. Denote by \(D(X,Y)\) the natural
density among rational primes of all common good primes satisfying
\eqref{eq:test}.

\begin{theorem}[Sharp multiplicity one]\label{thm:sharp}
The density \(D(X,Y)\) exists. If \eqref{eq:test} holds on a set
of upper natural density greater than \(39/40\), then
\[
       V_{X,\ell}\simeq V_{Y,\ell}\quad
       \text{as \(\Q_\ell[\G]\)-modules for every \(\ell\)}.
\]
In this case \eqref{eq:test} holds at every common good prime.

The bound is attained. More precisely, for each \(Z=X,Y\) take a
nonzero two-form \(\omega_Z\) defined over \(\Q\) and a nonzero
period \(P_Z=\int_{\gamma_Z}\omega_Z\) over a rational two-cycle.
Then \(D(X,Y)=39/40\) if and only if
\[
  E_X=E_Y=E,\qquad [E:\Q]=20,\qquad
  P_X/P_Y\notin E,\qquad (P_X/P_Y)^2\in E .
\]
This test is independent of the choices. In the equality case put
\(L=E(P_X/P_Y)\). Among common good primes, \eqref{eq:test} fails
exactly at the odd primes splitting completely in \(E\) but not in \(L\).
\end{theorem}

All isomorphisms here concern rational representations or rational Hodge
structures. We impose no compatibility with the intersection forms.
The equality criterion concerns the full agreement set. A subset of
density \(39/40\) could of course also occur when the two representations
are isomorphic.

\paragraph{Idea of the proof.}
After dividing the Frobenius traces by \(p\), congruence tests whether
their difference belongs to a fixed finite set of integers. Algebraic
Chebotarev counts those components of joint monodromy on which this
difference is constant. The connected group has no trivial constituent
on either transcendental part, so the only possible constant is zero.

There are two ways the traces can agree on a component. Both can vanish
because Frobenius permutes the field embeddings without fixed points.
Otherwise the two connected representations must share a constituent.
The joint Mumford--Tate theorem then gives a rational Hodge isomorphism
between the entire transcendental parts. The action on this isomorphism
over the common endomorphism field is a finite character. On components
fixing the field, independence of matrix coefficients detects every nontrivial
value of that character, even after summing over all embeddings.

\paragraph{Comparison.}
For semisimple \(\ell\)-adic representations of equal dimension \(r\),
Rajan's general trace criterion \cite[Theorem~1]{R} uses the threshold
\(1-1/(2r^2)\). His algebraic Chebotarev theorem
\cite[Theorem~3]{R} supplies the density input below.
Patankar and Rajan \cite[Theorem~2]{PR} compare normalized traces on
a set of positive upper density under a connectedness hypothesis on
one representation. In equal weight their conclusion is potential
equivalence, with a finite character twist under an additional
absolute irreducibility hypothesis. In our problem the dimensions may
differ, we start from a congruence, and disconnectedness accounts for
most of the agreement in the extremal examples. The specific calculation
needed here is the classification of the components on which agreement
holds identically.

\section{The fields attached to a pair}

Put \(d_Z=[E_Z:\Q]\). When \(T_X\simeq T_Y\), choose a Hodge
isomorphism \(f:T_X\to T_Y\) and rational generators \(\omega_Z\) as in
Theorem~\ref{thm:sharp}. After untwisting, define \(\alpha\) by
\begin{equation}\label{eq:alpha}
                       f_{\dR}(\omega_X)=\alpha\omega_Y .
\end{equation}
The de Rham realization over \(\qb\) will follow from the absolute Hodge
property of \(f\).

\begin{theorem}[Density formula]\label{thm:formula}
If \(T_X\) and \(T_Y\) are nonisomorphic rational Hodge structures, then
\begin{equation}\label{eq:separate}
 D(X,Y)=1-\frac{1}{d_X}-\frac{1}{d_Y}
                         +\frac{1}{[E_XE_Y:\Q]} .
\end{equation}
Otherwise \(E_X=E_Y=E\), say of degree \(d\), and \(L=E(\alpha)\) is
a finite Galois extension of \(\Q\) independent of all choices.
The extension \(L/E\) is cyclic. For \(m=[L:E]\) we have
\begin{equation}\label{eq:paired}
                 D(X,Y)=1-\frac1d+\frac{1}{dm}.
\end{equation}
In this second case the two Galois representations are isomorphic
at some \(\ell\) if and only if \(m=1\), and then they are isomorphic
at every \(\ell\).
\end{theorem}

\subsection{Hodge maps and their conjugates}

The Hodge structure \(T_Z\) is simple. Indeed it is polarizable, and
in a decomposition into simple summands only one summand can contain
the holomorphic line. The others would consist of rational classes of
type \((0,0)\), excluded by the Lefschetz \((1,1)\) theorem and the
nondegenerate divisor pairing. Thus every nonzero Hodge endomorphism
is invertible, and evaluation on the holomorphic line embeds the
endomorphism algebra into \(\C\). In particular it is a field.

We record why \(d_Z\le20\). Projectivity gives
\(\dim_{\Q}T_Z\le21\), a multiple of \(d_Z\). If \(T_Z\) is a line over
\(E_Z\), each embedding occurs once, so the holomorphic and
antiholomorphic lines give distinct conjugate embeddings. The field
is then CM. Indeed cup-product adjunction preserves \(E_Z\) and is
also adjunction for the positive Hermitian Hodge metric because Hodge
maps commute with the Weil operator. On an eigenvector for an embedding
\(\tau\) this gives \(\tau(u^*)=\overline{\tau(u)}\). Thus the
involution is nontrivial, its fixed field is totally real, and there
are no real embeddings. In particular \(d_Z=21\) is impossible.

We use two comparison facts. First, all rational Hodge maps between
the \(T_Z\) are absolute Hodge. To see this, work over \(\qb\),
choose primitive ample classes and orientations, and apply Madapusi
Pera \cite[Proposition~4.6(3)]{MP}. The primitive second motives belong
to the category generated by abelian motives for absolute Hodge cycles.
Adding the polarization lines and splitting off the divisor spaces
uses algebraic projectors. Full faithfulness over the algebraically
closed field \(\qb\), by Deligne's theorem as stated in
\cite[Theorem~1.3]{MP}, now applies to the Hom spaces. In particular
the maps have compatible Betti, de Rham over \(\qb\), and \'etale
realizations \cite[\S1.1 and Proposition~1.2]{MP}.

Conjugation by \(g\in\G\) takes such a map to another rational Hodge
map. On \'etale realizations it sends \(f_\ell\) to
\(\rho_Y(g)f_\ell\rho_X(g)^{-1}\), where \(\rho_Z\) denotes the
action on \(V_{Z,\ell}\). On the untwisted de Rham lines it sends
\(\alpha\) to \(g\alpha\) because the forms are rational.
Applied to endomorphisms, this shows that \(E_Z\subset\qb\) is
Galois over \(\Q\) and that the kernel of conjugation on \(E_Z\)
is exactly \(G_{E_Z}\).

If \(f\) exists, conjugation by \(f\) identifies the two endomorphism
fields with the same subfield \(E\) of \(\qb\), by evaluation on
the holomorphic lines. The space \(M=\Hom_{\Hdg}(T_X,T_Y)=Ef\)
identifies under this evaluation with the Galois-stable subspace
\(E\alpha\) of \(\qb\). The field it generates is \(L=E(\alpha)\),
since quotients of its nonzero elements recover \(E^\times\).
This proves normality and independence of choices. On \(G_E\) the
action on \(M\) is multiplication by the character
\begin{equation}\label{eq:character}
 \eta:G_E\longrightarrow E^\times,\qquad
 \eta(g)=g\alpha/\alpha,\qquad \ker\eta=G_L .
\end{equation}
Its image is a finite cyclic group of roots of unity. In particular
the same character, with all its embeddings, works at every \(\ell\).

\subsection{One common constituent}

Fix \(\ell\), let \(J\) be the Zariski closure of the joint image in
\(\GL(V_{X,\ell})\times\GL(V_{Y,\ell})\), and put \(H=J^\circ\).
The second comparison fact is that \(H\) is the Mumford--Tate group
of \(T_X\oplus T_Y\) after scalar extension to \(\Q_\ell\).
Indeed Commelin's theorem on the Tannakian subcategory satisfying the
Mumford--Tate conjecture applies to the direct sum of K3 motives
\cite[Theorem~10.3 and Remark~10.4(iii)]{C}. We can pass to a finite
extension defining a basis of each divisor space, then take the
orthogonal summands and Tate twists. Finite extension leaves the
identity component unchanged since a group is a finite union of
cosets of a finite-index subgroup. This use of joint monodromy
allows arbitrary relations between the factors.

Work over \(k=\overline{\Q}_\ell\) and put \(W_Z=V_{Z,\ell}\otimes k\).
The group \(H_k\) is reductive. Its invariant tensors are obtained
by extending scalars on the Hodge tensors. In particular
\begin{equation}\label{eq:invariants}
\begin{aligned}
 W_Z^{H_k}&=0, \qquad
 \End_{H_k}(W_Z)=E_Z\otimes_{\Q} k,\\
 \Hom_{H_k}(W_X,W_Y)&=\Hom_{\Hdg}(T_X,T_Y)\otimes_{\Q} k .
\end{aligned}
\end{equation}
The first equality uses Lefschetz \((1,1)\) again. The middle one
gives
\[
             W_Z=\bigoplus_{\tau:E_Z\hookrightarrow k} W_{Z,\tau}
\]
as a sum of pairwise inequivalent, nontrivial simple modules. Indeed,
the product of scalar algebras in the commutant leaves no room
for a proper summand in a block or for a map between different blocks.
Conjugation on \(E_Z\) shows that \(g\in\G\) takes the block for
\(\tau\) to the block for \(\tau\circ(g|_{E_Z})^{-1}\). Thus either
all labels are fixed or none is fixed.

If the two modules share one simple constituent, semisimplicity gives
a nonzero cross Hom in \eqref{eq:invariants}. The rational Hodge Hom
is therefore nonzero, and simplicity gives an isomorphism \(f\).
It matches every pair of equally labelled blocks. For \(g\in G_E\)
we have
\begin{equation}\label{eq:blocks}
 f_\ell^{-1}\rho_Y(g)f_\ell\big|_{W_{X,\tau}}
           =\tau(\eta(g))\,\rho_X(g)\big|_{W_{X,\tau}}
\end{equation}
by \eqref{eq:character}. All the actions just used on the endomorphism
and cross Hom spaces factor through the component group of \(J\),
by \eqref{eq:invariants}.

\section{Agreement on a component}

For \(p\ne\ell\) good for \(Z\), write \(F_p\) for geometric Frobenius
and \(a_Z(g)=\tr\rho_Z(g)\). The trace formula gives
\[
 n_Z(p)=1+p^2+p\big(\tr(F_p\mid\NS(Z_{\qb})_\Q)+a_Z(F_p)\big).
\]
The divisor representation has an integral lattice and finite image.
Thus \(p\,a_Z(F_p)\) is an integer. The Weil bounds give
\(\lvert a_Z(F_p)\rvert\le\dim T_Z\le21\) since the normalized
eigenvalues have absolute value one. Put \(A=a_X-a_Y\), viewed also
as a regular function on \(J\). Then
\begin{equation}\label{eq:locus}
 \eqref{eq:test}\quad\Longleftrightarrow\quad
           \prod_{j=-42}^{42}\big(A(F_p)-j\big)=0 .
\end{equation}
This is a closed conjugation-invariant condition in the ambient
product of general linear groups. The representations are continuous
and unramified outside finitely many primes. Rajan's algebraic
Chebotarev theorem \cite[Theorem~3]{R} therefore gives natural density
equal to the fraction of components contained in the locus. The
convention for Frobenius makes no difference to the count, since
inversion permutes components. More precisely, primes meeting the
locus on other components have density zero.

\begin{lemma}[Separation on a translate]\label{lem:separation}
Let \(U_i\) be pairwise inequivalent nontrivial simple modules of
\(H_k\), with actions \(r_i\). If the function
\[
                  h\longmapsto\sum_i\tr(B_i r_i(h)),
                \qquad B_i\in\End_k(U_i),
\]
is constant on \(H_k\), the constant and all the \(B_i\) are zero.
\end{lemma}

\begin{proof}
Adjoin the trivial module, using the negative of the constant as
its coefficient. The span of the group on this sum is a unital
algebra. It is semisimple because it acts faithfully on a semisimple
module. By the structure theorem for semisimple algebras over \(k\)
it is the product of the full matrix algebras on the distinct
simples, including \(k\) on the trivial one. The resulting linear
functional vanishes on the span, so testing one matrix unit at a time
gives every coefficient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formula}]
Every component has the form \(gH_k\), writing \(g\) also for the
image of a Galois element, by Zariski density. On a component
contained in \eqref{eq:locus}, connectedness forces \(A\) to be
constant. Compute \(A(gh)\) as \(h\) varies. If \(g\notin G_{E_Z}\),
no block of \(Z\) is fixed, so its trace vanishes identically.
Otherwise its contribution, up to the sign of the summand, is
\[
      \sum_{\tau}\tr\big(\rho_Z(g)|_{W_{Z,\tau}}\,
                                  h|_{W_{Z,\tau}}\big),
\]
with invertible coefficient on each block.

When the Hodge structures differ, the two lists of simple modules
are disjoint. Lemma~\ref{lem:separation} allows only components
outside both subgroups. Both subgroups contain the kernel of the component map, so their
images have respective proportions
\(1/d_X\) and \(1/d_Y\), and the intersection corresponds to
\(G_{E_XE_Y}\). Inclusion-exclusion gives \eqref{eq:separate}.

In the isomorphic case the components outside \(G_E\) all qualify.
For \(g\in G_E\), identify the two modules via \(f_\ell\). By
\eqref{eq:blocks} the coefficient of the block \(\tau\) is
\[
            \big(1-\tau(\eta(g))\big)\rho_X(g)|_{W_{X,\tau}} .
\]
Lemma~\ref{lem:separation} says that the sum is constant exactly
when every coefficient vanishes, equivalently \(g\in G_L\).
This gives \eqref{eq:paired}. In both cases the only constant is
zero. In particular residue agreement and equality of transcendental
traces differ by a set of density zero.

For \(m=1\) the traces agree on all of \(\G\), since they agree
on \(G_E\) and both vanish off it. In fact there is a rational Hodge
map intertwining at every \(\ell\). In \eqref{eq:alpha} rescale \(f\)
by \(\alpha^{-1}\in E^\times\). Its new coefficient is \(1\), hence
it is fixed by \(\G\) by injectivity of evaluation. Conversely an
isomorphism at a single \(\ell\) gives density one by the trace
formula, which forces the second case with \(m=1\). Varying
\(\ell\ne p\) proves the congruence at every common good prime.
\end{proof}

\section{The equality criterion}

In \eqref{eq:separate} the loss \(1-D(X,Y)\) is at least
\(\max(1/d_X,1/d_Y)\ge1/20\). In \eqref{eq:paired} with \(m>1\),
\[
            1-D(X,Y)=\frac{1-1/m}{d}\ \ge\ \frac{1}{40},
\]
with equality precisely for \(d=20\) and \(m=2\). This proves the
strict implication of Theorem~\ref{thm:sharp}.

Suppose now that both fields equal \(E\) of degree \(20\). Both
transcendental spaces have dimension \(20\), hence both surfaces
have geometric Picard rank two and CM. Every \(E\)-linear isomorphism
of these lines is a Hodge isomorphism. Indeed the inclusion of \(E\)
and its complex conjugate label the holomorphic and antiholomorphic
lines, and all other labels have type \((1,1)\) before twisting.

For clarity, let \(\mathcal P_Z\) be the image of rational two-cycles
under integration of \(\omega_Z\). Equivalently it is the image of
the rational dual of the untwisted transcendental space under evaluation
at \(\omega_Z\), since every such functional extends to all of
second cohomology. The dual is an \(E\)-line by precomposition, and
evaluation is \(E\)-linear for the chosen embedding and nonzero.
Thus \(\mathcal P_Z\) is an \(E\)-line in \(\C\).
By Betti--de Rham comparison, composing the functionals on \(Y\)
with \(f\) gives
\[
           \mathcal P_X=\alpha\mathcal P_Y,\qquad
           P_X/P_Y\in\alpha E^\times .
\]
In particular this ratio is algebraic. Since \(\eta\) in
\eqref{eq:character} has order \(m\), the least positive \(j\) such
that \(\alpha^j\in E\) is \(m\). This proves the claimed period test.

\paragraph{The exceptional primes individually.}
Let \(m=2\) and \(d=20\). At every common good \(p\), take
\(\ell\ne p\). Inertia acts trivially on both realizations by smooth
proper base change, hence on the Hom space and on \(L\). If \(p\)
does not split completely in \(E\), both traces are zero. If it splits
completely in \(L\), the traces agree. In the remaining case
\(\eta(F_p)=-1\), so the two integers \(p\,a_Z(F_p)\) are negatives
of one another.

Here \(p\) splits completely in \(E\). Base change \(X\) to \(E\) and
choose a place \(\mathfrak p\) above \(p\). The place below it in the
maximal real subfield splits in \(E\), and \(E_{\mathfrak p}=\Q_p\).
Ito's height formula \cite[Theorem~1.1(1)]{I} gives height one for
the reduction, which is unchanged by this base change. By
Bogomolov and Zarhin \cite[Lemma~1.4]{BZ}, the trace on untwisted
second cohomology is prime to \(p\). Subtracting the divisor
contribution preserves this property, so negation changes the
residue exactly when \(p\) is odd. This proves the prime-by-prime
assertion of Theorem~\ref{thm:sharp}.

\section{Two kinds of extremal pairs}

Use the smooth projective K3 models in Livn\'e, Sch\"utt and Yui
\cite[Tables~1--2]{LSY}, rows \(66\) and \(44\). In the indicated
Weierstrass coordinates a generator of the holomorphic line is
\(dt\wedge dx/y\). Indeed this residue form is regular on the smooth
affine surface, using another partial derivative where \(y=0\),
and extends along the zero section by the invariant differential.
At infinity use \(s=1/t,\ x'=s^4x,\ y'=s^6y\), giving
\(-ds\wedge dx'/y'\). The two equations there have constant terms
\(-(1+s^{11})\) and \(s\), respectively, with coefficient of
\(x'\) respectively zero and \(s^8\), so the total spaces are smooth
there. Scaling coordinates below gives isomorphisms of the smooth
projective models over the indicated extensions, since birational
maps between smooth projective K3 surfaces are isomorphisms.

\subsection{Quadratic twists of the order-66 surface}

Take \(a\in\Q^\times\) and the models
\[
  X:\ y^2=x^3-t(t^{11}+1),\qquad
  Y:\ a y^2=x^3-t(t^{11}+1).
\]
For a primitive \(66\)th root \(\zeta\), the automorphism scaling
\((x,y,t)\) by \((\zeta^2,\zeta^3,\zeta^6)\) multiplies the form by
\(\zeta^5\). Consequently \(E_X\) contains \(\Q(\zeta_{66})\), and
equality follows from \(\varphi(66)=20\). Pullback by the map
\(Y\to X\) multiplying \(y\) by \(\sqrt a\) gives \(\alpha=1/\sqrt a\).
Thus if \(\sqrt a\notin E_X\), then \(D(X,Y)=39/40\).
For instance \(a=2\) works because \(\Q(\zeta_{66})=\Q(\zeta_{33})\)
is unramified at two. For this pair the odd common good primes
of disagreement are exactly
\[
                  p\equiv1\pmod{66},\qquad
                  p\equiv3\text{ or }5\pmod{8}.
\]
This proves attainment in Theorem~\ref{thm:sharp}. If instead
\(\sqrt a\in E_X\), the representations are isomorphic for every
\(\ell\), even when \(a\) is a nonsquare in \(\Q\).

\paragraph{A direct count.}
There is also an elementary check of sharpness. For \(p\nmid 66\)
the displayed model of \(X\) has good reduction. The simple roots of
\(t^{12}+t\) give smooth total space at the cusps, and the fibre at
infinity is smooth. Let \(\lambda\) be the quadratic character modulo
\(p\), extended by zero. Counting each cubic with its point at infinity gives
\[
 n_X(p)-1\equiv
 \sum_{x,t\in\F_p}\lambda(x^3-t^{12}-t)
      +\sum_{x\in\F_p}\lambda(x^3-1)\pmod p .
\]
For \(Y\) the right side is multiplied by \(\lambda(a)\) at primes
where \(a\) is a unit. If \(p\equiv2\pmod3\), cubing is bijective and
both sums vanish. Otherwise put \(p=6k+1\) and replace
\(\lambda(u)\) by \(u^{3k}\). Summing over \(x\) retains only
\(x^{6k}\), with sum \(-1\). This leaves the factor
\((-1)^k\binom{3k}{2k}\) times
\[
                  -\sum_{t\in\F_p}(t^{12}+t)^k-1 .
\]
In the expansion the exponents are \(k+11j\) for \(0\le j\le k\).
The term of degree \(12k\) cancels the last \(-1\). The only other
possible contribution has degree \(6k\), requiring \(j=5k/11\).
Thus \(n_X(p)\equiv1\pmod p\) off the split primes, while for \(p=66q+1\)
\[
      n_X(p)-1\equiv(-1)^{11q}\binom{33q}{22q}\binom{11q}{5q}
                            \not\equiv0\pmod p .
\]
At \(p=67\) this gives \(n_X(p)\equiv23\) and, for \(a=2\),
\(n_Y(p)\equiv46\). The two disagreement classes modulo \(264\)
given by the simultaneous congruences have combined density \(2/\varphi(264)=1/40\).

\subsection{When the character does not descend}

For any extremal pair the character \(\eta\) is quadratic on \(G_E\)
and invariant under conjugation by \(\G\), since \(L/\Q\) is Galois
and \(\Gal(L/E)\) has order two. A quadratic twist over \(\Q\) exists
at the level of representations exactly when
\begin{equation}\label{eq:descent}
              L=EK\quad\text{for a quadratic field }K/\Q .
\end{equation}
Indeed, if \(V_{Y,\ell}\simeq V_{X,\ell}\otimes\chi\) for a quadratic
character \(\chi\) of \(\G\), the twisting map is fixed over
\(\ker\chi\), hence by \(H\). By \eqref{eq:invariants} it belongs to
\(M\otimes\Q_\ell\), on which \(G_E\) acts by the single sign \(\eta\).
Thus \(\chi|_{G_E}=\eta\), giving \eqref{eq:descent}. Conversely
the character of \(K\) gives the correct traces on \(G_E\) by
\eqref{eq:blocks} and off \(G_E\) by vanishing. Equality of traces
gives isomorphism by semisimplicity and Brauer--Nesbitt. Here
semisimplicity for the full group follows by averaging an
\(H\)-equivariant projection over the finite group of components.

For a failure of \eqref{eq:descent}, take \(a=-11,\ b^4=a\) and
\[
     X:\ y^2=x^3+x+t^{11},\qquad
     Y:\ y^2=x^3+a^{-1}x+a^4 t^{11}.
\]
With \(\zeta\) now primitive of order \(44\), scaling \((x,y,t)\)
by \((-1,\zeta^{11},\zeta^2)\) acts on the form by \(\zeta^{13}\).
Thus \(E_X=\Q(\zeta_{44})=E\), again of degree \(20\).
The map
\[
          Y\longrightarrow X,\qquad
          (x,y,t)\longmapsto (b^2x,b^3y,b^2t)
\]
pulls the form back to \(b\,dt\wedge dx/y\). Indeed dividing the
transformed equation by \(b^6\) gives coefficients \(b^{-4}\)
and \(b^{16}\). Thus \(\alpha=b\).

We have \(i\in E\) and \(b^2\in E\), since the quadratic subfield
of \(\Q(\zeta_{11})\) is \(\Q(\sqrt{-11})\). But \(b\notin E\).
The polynomial \(z^4+11\) is Eisenstein at the inert prime \(11\)
of \(\Q(i)\). In its splitting field \(\Q(i,b)\) the automorphism
fixing \(i\) and sending \(b\) to \(ib\) has order four and is
inverted by complex conjugation. This field is nonabelian over
\(\Q\), whereas \(E/\Q\) is abelian. Hence \(L=E(b)\) is quadratic
over \(E\) and nonabelian over \(\Q\). Every compositum in
\eqref{eq:descent} would be abelian. The density is \(39/40\)
although no quadratic character of \(\G\) relates the two
transcendental representations.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.


\begin{thebibliography}{9}
\raggedright
\bibitem{BZ}
F.~A. Bogomolov and Yu.~G. Zarhin,
\emph{Ordinary reduction of K3 surfaces},
\href{https://arxiv.org/pdf/0902.1548}{arXiv:0902.1548v2} (2009).

\bibitem{C}
J. Commelin, \emph{The Mumford--Tate conjecture for products of abelian
varieties}, Algebraic Geometry \textbf{6} (2019), 650--677.
\href{https://doi.org/10.14231/AG-2019-028}{doi:10.14231/AG-2019-028}.

\bibitem{I}
K. Ito, \emph{On the supersingular reduction of K3 surfaces with
complex multiplication},
\href{https://arxiv.org/pdf/1710.00225v3}{arXiv:1710.00225v3} (2018).

\bibitem{LSY}
R. Livn\'e, M. Sch\"utt and N. Yui,
\emph{The modularity of K3 surfaces with non-symplectic group actions},
\href{https://arxiv.org/pdf/0904.1922v2}{arXiv:0904.1922v2} (2009).

\bibitem{MP}
K. Madapusi Pera, \emph{The Tate conjecture for K3 surfaces in odd
characteristic},
\href{https://arxiv.org/pdf/1301.6326v3}{arXiv:1301.6326v3} (2014).

\bibitem{PR}
V.~M. Patankar and C.~S. Rajan,
\emph{Distinguishing Galois representations by their normalized traces},
\href{https://arxiv.org/pdf/1609.09724v1}{arXiv:1609.09724v1} (2016).

\bibitem{R}
C.~S. Rajan, \emph{On strong multiplicity one for \(\ell\)-adic
representations}, Int. Math. Res. Not. 1998, no.~3, 161--172.
\href{https://doi.org/10.1155/S1073792898000142}{doi:10.1155/S1073792898000142}.
\end{thebibliography}
\end{document}